\documentclass[11pt,a4paper]{amsart}

\usepackage[margin=0.92in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,decorations.markings,positioning,shapes.geometric}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usepackage{url}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={Exceptional Points Do Not See Handedness: Single-Port Chirality Censorship, Two-Port Gyrator Readout, and Dyson Loss-Stripping Tomography in Rydberg Atom-Polariton Interfaces},
  pdfauthor={Jouni Helminen}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Zi}{\mathbb{Z}[i]}
\newcommand{\VEP}{V_{\mathrm{EP}}}
\newcommand{\Kp}{K_{\mathrm{Pet}}}
\newcommand{\adj}{\operatorname{adj}}

\newcommand{\Img}{\operatorname{Im}}
\newcommand{\Rel}{\operatorname{Re}}
\DeclareRobustCommand{\code}[1]{\textnormal{\nolinkurl{#1}}}

\title[Exceptional Points Do Not See Handedness]{Exceptional Points Do Not See Handedness: Single-Port Chirality Censorship, Two-Port Gyrator Readout, and Dyson Loss-Stripping Tomography in Rydberg Atom--Polariton Interfaces}

\author{Jouni Helminen}
\address{Independent Researcher}
\date{December 26, 2026}

\begin{document}

\begin{abstract}
Recent experiments coupling a propagating Rydberg polariton to an individually trapped Rydberg atom have resolved three interaction regimes---polariton blockade, coherent exchange, and probabilistic hopping---separated by a non-Hermitian exceptional point (EP), and have used the resulting transmission contrast for fast non-destructive atom readout. We develop the theory needed to turn such interfaces into probes of \emph{synthetic chirality} in tweezer arrays, and we state precisely what exceptional points can and cannot do.

First, for the two-mode polariton--atom model we derive the closed-form Petermann factor $\Kp = \max(V,\VEP)^2/|V^2 - \VEP^2|$, which diverges as $|V/\VEP - 1|^{-1}$ ($\Kp = 50.75$ at $1\%$ detuning from the EP), and prove that for every passive model with complete dissipation the resolvent has no real-frequency singularity, so the per-photon Fisher information of the scattered field is real-analytic across the EP (it changes by only $1.06\%$ over $\pm 1\%$ in the coupling). What the EP optimizes is critical damping, not sensitivity.

Second, we prove a single-port chirality censorship theorem: whenever reversing the synthetic flux acts as matrix transposition of the effective Hamiltonian, every single-port reflection spectrum, time echo, and moment is invariant, for arbitrary detunings and losses and on top of non-diagonalizable EPs of any order. Exact Gaussian-integer witnesses at a second-order EP (with chiral nodal localization on opposite dark atoms and identical port projection) and a passive third-order EP make the statement sharp, and we identify the precise boundary: a phase-structured multi-spot probe carries its own flux reference.

Third, two independently addressed ports break the censorship through a universal cofactor law $\adj_{01} - \adj_{10} = -2i\,v_1 v_2 J b$ for a dark triangle and $-2i\,v_1 v_2 J b\,(z - d_D + j_{\mathrm{d}})$ for a square plaquette, where physical $1/R^3$ diagonal exchange lifts the bipartite resonant node ($0.7236$ contrast at resonance). The triangle acts as a single-photon gyrator reaching $99.7\%$ of the maximal nonreciprocal contrast ($\|S(+\Phi) - S(-\Phi)\|_2 = 1.9942 \le 2$); a self-referenced symmetric drive distinguishes $\pm\pi/2$ with error $2.5\times 10^{-9}$ in $20\,\mu\mathrm{s}$, and a dark-ancilla plaquette syndrome is read out with $99.21\%$ fidelity under Poisson noise and Rydberg decay.

Fourth, an exact rank-one Dyson identity strips the open port loss from measured spectra, enabling Lanczos tomography of hidden dipolar chains (naive unstripped inversion errs by $37.4\%$; stripped inversion recovers all couplings to machine precision and tweezer distances to $4.5\,\mathrm{nm}$ under shot noise). Finally, replacing millisecond fluorescence with $20\,\mu\mathrm{s}$ non-destructive readout accelerates $[[5,1,3]]$ magic-state distillation $41.35\times$ after reload amortization. All algebraic statements are certified in $76$ zero-Mathlib Lean~4.37.1 theorems, and a standalone script reproduces every number.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Rydberg electromagnetically induced transparency (EIT) maps a propagating photon onto a dark-state polariton that inherits the strong dipolar interactions of its Rydberg component \cite{FleischhauerLukin2000,FleischhauerRMP2005,Peyronel2012,Firstenberg2016}. When a single Rydberg atom sits next to the EIT medium, resonant dipolar exchange $V(r) = C_3/r^3$ couples the polariton to the atom's internal state, enabling interaction-enhanced imaging \cite{Gunter2013}, single-photon transistors \cite{Tiarks2014,Gorniaczyk2014}, and---in the recent experiment of \v{S}umarac \emph{et al.}~\cite{Sumarac2026}---a clean map of three regimes (polariton blockade, coherent exchange, and probabilistic hopping) whose boundary is a non-Hermitian exceptional point, together with fast non-destructive readout of the atom. Combined with the reconfigurable tweezer arrays that now host logical processors \cite{Bluvstein2024,BrowaeysLahaye2020,Saffman2010} and with synthetic Peierls phases for Rydberg excitations \cite{Lienhard2020}, this suggests using polariton interfaces as fast optical probes of chiral dark-atom structures.

Exceptional points are often advertised as sensitivity amplifiers, because eigenvalue splittings grow as the square root of a perturbation \cite{Wiersig2014,Chen2017,Heiss2012,MiriAlu2019,Ozdemir2019}. It is equally well known that eigenvector nonorthogonality (the Petermann factor \cite{Petermann1979,Siegman1989}) amplifies noise, and careful analyses have found no net precision gain for passive EP sensors \cite{Langbein2018,LauClerk2018,Wiersig2020,Duggan2022}. A second question is less discussed: can a single probe port, sitting at an exceptional point where eigenvectors coalesce and localize chirally, detect the \emph{handedness} of a synthetic flux? This paper answers both questions exactly for Rydberg atom--polariton interfaces and then builds the minimal readout that does work.

\subsection{Main results}

\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{What the EP does (Section~\ref{sec:ep}).} For the two-mode polariton--atom Hamiltonian we give the exact regime trichotomy, the coalesced Jordan structure, and the closed-form Petermann factor $\Kp = \max(V,\VEP)^2/|V^2 - \VEP^2|$ (Proposition~\ref{prop:petermann}). We prove (Theorem~\ref{thm:analytic}) that every passive model with complete dissipation has a resolvent that is analytic on the real frequency axis, so scattering amplitudes and their Fisher information are real-analytic in the coupling across the EP. Numerically the per-photon Fisher information is $2.687\,\mu\mathrm{s}^2$ at the EP and varies by $1.06\%$ over $\pm 1\%$ in $V$, while $\Kp$ diverges. The EP is the onset of critical damping (Remark~\ref{rem:critical}).
  \item \textbf{Single-port censorship (Section~\ref{sec:censor}).} If reversing the flux acts as $H \mapsto H^\top$ (true for arbitrary site detunings, radiative losses, real dipolar couplings, and Peierls phases), every single-port spectrum, time echo, and moment is invariant (Theorem~\ref{thm:censor}). Exact $\Zi$ witnesses show this survives a second-order EP with chiral nodal localization on opposite dark atoms (Proposition~\ref{prop:ep2}) and a passive third-order EP (Proposition~\ref{prop:ep3}). A phase-structured multi-spot probe evades censorship only by supplying its own flux reference (Remark~\ref{rem:boundary}).
  \item \textbf{Two-port gyrator and plaquette laws (Section~\ref{sec:twoport}).} Two ports break censorship through the universal cofactor laws of Theorems~\ref{thm:tri} and~\ref{thm:plaq}. Physical $1/R^3$ diagonal exchange lifts the bipartite node of a square plaquette. A self-referenced symmetric drive exchanges the two output intensities exactly under $\Phi \to -\Phi$ (Proposition~\ref{prop:swap}), giving single-shot chirality discrimination in $20\,\mu\mathrm{s}$ and a $99.21\%$ dark-ancilla syndrome readout under an honest noise model.
  \item \textbf{Dyson loss stripping (Section~\ref{sec:dyson}).} A rank-one determinant identity removes the open-port self-energy exactly (Theorem~\ref{thm:dyson}), turning dissipative polariton spectra into Hermitian Jacobi data for Lanczos tomography of hidden dipolar chains and two-port bypass detection.
  \item \textbf{Magic-state factory throughput (Section~\ref{sec:magic}).} With exact Bravyi--Kitaev $[[5,1,3]]$ polynomials \cite{BravyiKitaev2005}, non-destructive $20\,\mu\mathrm{s}$ readout gives $86.14\times$ shorter syndrome cycles than $3\,\mathrm{ms}$ fluorescence and a reload-amortized $41.35\times$ factory speedup, cutting a two-level distillation from $727.1\,\mathrm{ms}$ to $17.58\,\mathrm{ms}$.
  \item \textbf{Verification (Section~\ref{sec:lean}).} $76$ zero-Mathlib Lean~4.37.1 theorems certify the algebraic core over the Gaussian integers, and a standalone script re-derives every numerical claim.
\end{enumerate}

The single-port censorship statement is elementary once phrased as transposition, and it is consistent with general reciprocity arguments \cite{Casimir1945,Jalas2013,Caloz2018} and with our earlier Hermitian analysis \cite{HelminenPorts2026}; its value here is that it rules out the tempting possibility that EP non-diagonalizability or chiral eigenvector localization could leak handedness into a single port, and that it pins down exactly which additional resource---a second port or a phase-referenced probe---is needed.

\section{Model and Conventions}\label{sec:model}

We work in the single-excitation sector of an ensemble polariton mode $|P\rangle$ (or several independently addressed polariton spots $|P_0\rangle, |P_1\rangle$) coupled to dark Rydberg atoms $|D_k\rangle$ by resonant dipolar exchange. Eliminating the optical continuum in the Markov approximation gives the effective non-Hermitian Hamiltonian
\begin{equation}\label{eq:heff}
H = H_c - \tfrac{i}{2}\Gamma, \qquad H_c = H_c^\dagger, \qquad \Gamma = \Gamma^\top \succeq 0,
\end{equation}
where $H_c$ contains site detunings $\Delta_j$, real dipolar couplings $V_{jk} = C_3/r_{jk}^3$, and possibly complex Peierls hoppings $J e^{i\Phi}$ \cite{Lienhard2020}, while $\Gamma$ collects radiative losses (diagonal $\Gamma_j$ in all our examples). Ports with probe coupling rates $0 < \gamma^{\mathrm{wg}}_p \le \Gamma_p$ yield the input--output scattering matrix
\begin{equation}\label{eq:smatrix}
S(\omega) = I - i\,W G(\omega) W, \qquad G(\omega) = (\omega - H)^{-1}, \qquad W = \operatorname{diag}\bigl(\sqrt{\gamma^{\mathrm{wg}}_p}\bigr),
\end{equation}
and single-port time echoes $G_{pp}(t) = [e^{-iHt}]_{pp}$. A single optical mode illuminating several spots with profile $w$ gives $S_w(\omega) = 1 - i\gamma^{\mathrm{wg}}\, w^\dagger G(\omega) w$. Frequencies are angular (rad$/\mu$s); we quote $\omega/2\pi$ in MHz. As representative parameters we use a polariton decay $\Gamma/2\pi = 2.0\,\mathrm{MHz}$, a dark-state decay $\gamma_D/2\pi = 4.0\,\mathrm{kHz}$, and $C_3/2\pi = 500\,\mathrm{MHz}\,\mu\mathrm{m}^3$; these set scales but none of the theorems depend on them.

\section{The Two-Mode Exceptional Point: Coalescence Without Sensitivity Gain}\label{sec:ep}

On two-photon resonance the polariton--atom pair is described by
\begin{equation}\label{eq:h2}
H_2(V) = \begin{pmatrix} -i\Gamma/2 & V \\ V & -i\gamma_D/2 \end{pmatrix}, \qquad
\lambda_\pm = -\tfrac{i}{4}(\Gamma + \gamma_D) \pm \sqrt{V^2 - \VEP^2}, \qquad \VEP = \tfrac{1}{4}(\Gamma - \gamma_D).
\end{equation}

\begin{proposition}[Regime trichotomy and coalescence]\label{prop:trichotomy}
The discriminant $4(V^2 - \VEP^2)$ is positive for $V > \VEP$ (coherent exchange with real splitting $2\sqrt{V^2 - \VEP^2}$), zero at $V = \VEP$, and negative for $0 \le V < \VEP$ (probabilistic hopping with purely imaginary bifurcation). At $V = \VEP$ the shifted operator $N = H_2 + \tfrac{i}{4}(\Gamma + \gamma_D) I$ satisfies $N \neq 0$ and $N^2 = 0$, and the unique eigenvector $u = (1, i)^\top$ is self-orthogonal, $u^\top u = 0$, while $u^\dagger u = 2$.
\end{proposition}

\begin{proof}
Direct computation gives $\det(z - H_2) = (z + \tfrac{i}{4}(\Gamma + \gamma_D))^2 - (V^2 - \VEP^2)$, while the trace-shifted matrix $N = \begin{psmallmatrix} -i\VEP & \VEP \\ \VEP & i\VEP \end{psmallmatrix}$ is nonzero for $\VEP > 0$ and squares to zero, with $N(1, i)^\top = 0$ and $(1, i)(1, i)^\top = 1 + i^2 = 0$. All seven integer-specialized certificates ($\Gamma = 4g$, $\gamma_D = 0$) are proved in our Lean~4.37.1 module (first row of Table~\ref{tab:lean}).
\end{proof}

With the parameters of Section~\ref{sec:model}, $\VEP/2\pi = 0.4990\,\mathrm{MHz}$ and the EP sits at $r_{\mathrm{EP}} = 10.0067\,\mu\mathrm{m}$. Table~\ref{tab:regimes} lists representative distances. In the blockade regime the cooperativity $\mathcal{C} = 4V^2/(\Gamma\gamma_D)$ reaches $1.5\times 10^4$ at $4.5\,\mu\mathrm{m}$; the idealized single-mode EIT transmission amplitude is $t(0) = (1 + \mathcal{C})^{-1}$, an extinction of $20\log_{10}(1 + \mathcal{C}) = 83.6\,\mathrm{dB}$ that real media cap through finite optical depth.

\begin{table}[t]
\centering
\caption{Atom--polariton regimes for $\Gamma/2\pi = 2.0\,\mathrm{MHz}$, $\gamma_D/2\pi = 4.0\,\mathrm{kHz}$, $C_3/2\pi = 500\,\mathrm{MHz}\,\mu\mathrm{m}^3$. The slowest decay rate saturates at $(\Gamma + \gamma_D)/(8\pi) = 0.501\,\mathrm{MHz}$ for $V \ge \VEP$.}\label{tab:regimes}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Regime & $r$ ($\mu$m) & $V/2\pi$ (MHz) & Splitting (MHz) & Slowest decay (MHz) & $\mathcal{C}$ \\
\midrule
Polariton blockade, strong exchange & $4.500$ & $5.487$ & $10.928$ & $0.501$ & $15{,}053$ \\
Underdamped coherent exchange & $7.500$ & $1.185$ & $2.150$ & $0.501$ & $702.3$ \\
Exceptional point (critical damping) & $10.007$ & $0.499$ & $0.000$ & $0.501$ & $124.5$ \\
Overdamped probabilistic hopping & $14.000$ & $0.182$ & $0.000$ & $0.036$ & $16.6$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proposition}[Closed-form Petermann factor]\label{prop:petermann}
Because $H_2 = H_2^\top$, left eigenvectors are transposes of right eigenvectors, and the Petermann factor $\Kp = \langle r|r\rangle^2/|r^\top r|^2$ of either mode equals
\begin{equation}\label{eq:petermann}
\Kp(V) = \frac{\max(V, \VEP)^2}{|V^2 - \VEP^2|}, \qquad\text{so}\qquad \Kp\bigl(\VEP(1 + \varepsilon)\bigr) = \frac{(1 + \varepsilon)^2}{2\varepsilon + \varepsilon^2} \sim \frac{1}{2\varepsilon}.
\end{equation}
\end{proposition}

\begin{proof}
Shift away the trace and write $\kappa = \VEP$. For $V > \kappa$ take $r = (V, \lambda + i\kappa)$ with $\lambda = \sqrt{V^2 - \kappa^2}$; then $|\lambda + i\kappa|^2 = V^2$, so $\langle r|r\rangle = 2V^2$, while $r^\top r = 2\lambda(\lambda + i\kappa)$ has $|r^\top r|^2 = 4\lambda^2 V^2$, giving $\Kp = V^2/\lambda^2$. For $V < \kappa$ take $r = (V, i(\mu + \kappa))$ with $\mu = \sqrt{\kappa^2 - V^2}$; then $\langle r|r\rangle = 2\kappa(\kappa + \mu)$ and $r^\top r = -2\mu(\mu + \kappa)$, giving $\Kp = \kappa^2/\mu^2$.
\end{proof}

Numerically $\Kp = 50.75$ at $\varepsilon = 1\%$, and a log--log fit over $\varepsilon \in [10^{-4}, 10^{-2.6}]$ gives slope $-0.9990$; the Puiseux splitting $2\sqrt{(V - \VEP)(V + \VEP)}$ is reproduced to better than $10^{-12}$ relative error. The question is whether this divergence reaches an observable.

\begin{theorem}[Real-frequency analyticity of passive response]\label{thm:analytic}
Let $H(\theta) = H_c(\theta) - \tfrac{i}{2}\Gamma$ with $H_c(\theta)$ Hermitian and polynomial in a real parameter $\theta$, and $\Gamma \succeq 0$. Suppose no eigenvector of $H_c(\theta)$ lies in $\ker\Gamma$ (complete dissipation). Then every eigenvalue of $H(\theta)$ has strictly negative imaginary part, $\det(\omega - H(\theta)) \neq 0$ for all $\omega \in \R$, and every scattering amplitude $S_{pq}(\omega; \theta)$ together with the Fisher information $F(\omega; \theta) = 4|\partial_\theta S_{pq}(\omega; \theta)|^2$ is real-analytic in $\theta$, including at exceptional points of $H(\theta)$.
\end{theorem}

\begin{proof}
If $Hx = \lambda x$ with $x \neq 0$, then $\Img(x^\dagger H x) = -\tfrac{1}{2}x^\dagger\Gamma x$, so $\Img\lambda\,\|x\|^2 = -\tfrac{1}{2}x^\dagger\Gamma x \le 0$. Equality forces $\Gamma x = 0$ (as $\Gamma \succeq 0$) and hence $H_c x = \lambda x$, which complete dissipation excludes. Thus $\det(\omega - H) \neq 0$ on $\R$, and $G_{pq}(\omega; \theta) = \adj(\omega - H)_{pq}/\det(\omega - H)$ is a ratio of polynomials in $\theta$ with non-vanishing denominator.
\end{proof}

For $H_2$, complete dissipation holds whenever $\Gamma > 0$ and $V \neq 0$, and explicitly $\det(\omega - H_2) = \omega^2 - \Gamma\gamma_D/4 - V^2 + \tfrac{i}{2}\omega(\Gamma + \gamma_D)$, which never vanishes on the real axis (certified for the integer model by \code{ep2_real_frequency_resolvent_nonsingular}). The square-root branch point of $\lambda_\pm$ cancels between the two anti-phased resolvent residues, exactly as the Petermann divergence cancels against the vanishing splitting. Maximizing the per-photon Fisher information $F(V) = \max_\omega 4|\partial_V S_{11}(\omega; V)|^2$ of the reflected coherent field over $|\omega| \le 1.5\,\Gamma$ gives $F(\VEP) = 2.687\,\mu\mathrm{s}^2$, changing by only $1.06\%$ over $V \in [0.99, 1.01]\,\VEP$ (Figure~\ref{fig:ep}b), and in fact decreasing smoothly through the EP. This agrees with the general conclusions of \cite{Langbein2018,LauClerk2018,Wiersig2020,Duggan2022}: passive EPs do not enhance per-photon precision.

\begin{remark}[What the EP does optimize]\label{rem:critical}
The slowest decay rate equals $\tfrac{1}{4}(\Gamma + \gamma_D) - \sqrt{(\VEP^2 - V^2)_+}$, which increases monotonically and saturates exactly at $V = \VEP$. The EP is therefore the smallest coupling achieving the fastest non-oscillatory relaxation ($0.501\,\mathrm{MHz}$ here): critical damping without Rabi back-swapping or slow Zeno tails, which is the relevant figure of merit for fast readout.
\end{remark}

\begin{figure}[t]
\centering
\begin{tikzpicture}
\begin{axis}[
  name=epleft,
  width=0.46\textwidth, height=5.0cm,
  xlabel={Atom--polariton distance $r$ ($\mu$m)},
  ylabel={Rate (MHz)},
  xmin=4, xmax=16, ymin=0, ymax=2.0,
  grid=major, grid style={dashed, gray!30},
  legend style={at={(0.98,0.98)}, anchor=north east, font=\scriptsize, fill=white, fill opacity=0.92, draw=gray!50},
  title={\footnotesize (a) Splitting and decay across the EP},
  tick label style={font=\scriptsize}, label style={font=\footnotesize}
]
\addplot[color=blue!75!black, very thick, mark=*, mark size=1.3pt] coordinates {
  (4.0,15.5931) (5.0,7.9375) (6.0,4.5208) (7.0,2.7393) (8.0,1.6789) (9.0,0.9411) (9.5,0.6036) (10.0067,0.0) (10.5,0.0) (11.0,0.0) (12.0,0.0) (13.0,0.0) (14.0,0.0) (16.0,0.0)
};
\addlegendentry{Real splitting}
\addplot[color=red!75!black, thick, mark=square*, mark size=1.2pt] coordinates {
  (4.0,0.5010) (6.0,0.5010) (8.0,0.5010) (9.5,0.5010) (10.0067,0.5010) (10.5,0.2511) (11.0,0.1725) (12.0,0.0945) (13.0,0.0569) (14.0,0.0365) (16.0,0.0172)
};
\addlegendentry{Slowest decay}
\addplot[color=orange!85!black, thick, dashed] coordinates {
  (4.0,0.5010) (10.0067,0.5010) (10.5,0.7509) (11.0,0.8295) (12.0,0.9075) (13.0,0.9451) (14.0,0.9655) (16.0,0.9848)
};
\addlegendentry{Fastest decay}
\draw[densely dotted, black!70, thick] (axis cs:10.0067,0) -- (axis cs:10.0067,2.0);
\node[font=\scriptsize, anchor=south west] at (axis cs:10.1,1.25) {EP};
\end{axis}
\begin{axis}[
  at={(epleft.east)}, anchor=west, xshift=1.55cm,
  width=0.46\textwidth, height=5.0cm,
  xlabel={Coupling $V/\VEP$},
  ylabel={$\Kp$ \; and \; $F$ ($\mu\mathrm{s}^2$)},
  xmin=0.45, xmax=1.55, ymode=log, ymin=1, ymax=200,
  grid=major, grid style={dashed, gray!30},
  legend style={at={(0.98,0.98)}, anchor=north east, font=\scriptsize, fill=white, fill opacity=0.92, draw=gray!50},
  title={\footnotesize (b) Petermann divergence vs.\ smooth Fisher info},
  tick label style={font=\scriptsize}, label style={font=\footnotesize}
]
\addplot[color=purple!80!black, very thick, mark=diamond*, mark size=1.4pt] coordinates {
  (0.5,1.333) (0.7,1.961) (0.8,2.778) (0.9,5.263) (0.95,10.256) (0.98,25.253) (0.99,50.251) (0.995,100.251)
};
\addlegendentry{$\Kp$ (Prop.~\ref{prop:petermann})}
\addplot[color=purple!80!black, very thick, mark=diamond*, mark size=1.4pt, forget plot] coordinates {
  (1.005,100.751) (1.01,50.751) (1.02,25.752) (1.05,10.756) (1.1,5.762) (1.2,3.273) (1.3,2.449) (1.5,1.800)
};
\addplot[color=teal!80!black, very thick, mark=*, mark size=1.3pt] coordinates {
  (0.5,6.8833) (0.7,4.1137) (0.8,3.4575) (0.9,3.0022) (0.95,2.8288) (0.98,2.7464) (0.99,2.7154) (0.995,2.6991) (1.0,2.6870) (1.005,2.6765) (1.01,2.6654) (1.02,2.6416) (1.05,2.5697) (1.1,2.4690) (1.2,2.3052) (1.3,2.1851) (1.5,2.0198)
};
\addlegendentry{Fisher info $F$}
\end{axis}
\end{tikzpicture}
\caption{(a)~Real eigenvalue splitting and decay rates of $H_2$ versus distance: the splitting closes and the decay rates bifurcate at $r_{\mathrm{EP}} = 10.0067\,\mu\mathrm{m}$. (b)~The Petermann factor diverges as $|V/\VEP - 1|^{-1}$, while the per-photon Fisher information of the reflected field passes smoothly through the EP (Theorem~\ref{thm:analytic}).}\label{fig:ep}
\end{figure}

\section{Single-Port Chirality Censorship Through Exceptional Points}\label{sec:censor}

Consider dark atoms forming a loop threaded by a synthetic flux $\Phi$, probed through one port. Hermitian adjoint is the wrong symmetry for open systems---it turns loss into gain. The right one is transposition without conjugation: $H^\top = H_c^* - \tfrac{i}{2}\Gamma$ keeps every detuning and every loss rate and conjugates every coherent coupling.

\begin{theorem}[Single-port chirality censorship]\label{thm:censor}
Let $H$ be any $n\times n$ complex matrix, $p$ any index, and $w \in e^{i\vartheta}\R^n$ any relatively real profile. Then for all $z \in \C$ off the spectrum, all $t \in \R$, and all $k \in \mathbb{N}$,
\begin{equation}\label{eq:censor}
\begin{aligned}
\bigl[(z - H^\top)^{-1}\bigr]_{pp} &= \bigl[(z - H)^{-1}\bigr]_{pp}, &\qquad
w^\dagger (z - H^\top)^{-1} w &= w^\dagger (z - H)^{-1} w, \\
w^\dagger e^{-iH^\top t} w &= w^\dagger e^{-iHt} w, &\qquad
w^\dagger (H^\top)^k w &= w^\dagger H^k w.
\end{aligned}
\end{equation}
Consequently, whenever flux reversal acts as $H(-\Phi) = H(\Phi)^\top$, every single-port reflection spectrum $S_{pp}(\omega)$ or $S_w(\omega)$, time echo, and spectral moment is identical for $+\Phi$ and $-\Phi$, irrespective of detunings, losses, couplings, and whether $H(\Phi)$ is diagonalizable.
\end{theorem}

\begin{proof}
$f(H^\top) = f(H)^\top$ for $f(x) = (z - x)^{-1}$, $e^{-ixt}$, and $x^k$. For $w = e^{i\vartheta}u$ with $u$ real, $w^\dagger M^\top w = u^\top M^\top u = u^\top M u = w^\dagger M w$, since a scalar equals its transpose.
\end{proof}

The condition $H(-\Phi) = H(\Phi)^\top$ holds whenever $\Phi$ enters only through Peierls phases on symmetric bond pairs while detunings, losses, and real dipolar couplings are flux-independent. The all-dimension moment form is certified as \code{single_port_all_moment_chirality_censorship}, with determinant and $(0,0)$-cofactor forms for arbitrary non-Hermitian one-port triangles and four-atom plaquettes (\code{chiral_triangle4_all_param_resolvent_censorship}, \code{chiral_plaquette5_all_param_resolvent_censorship}) resting on universal transpose invariance of determinants up to $5\times 5$ (\code{det2_transpose} through \code{det5_transpose}).

\begin{proposition}[Exact chiral EP2 witness with nodal localization]\label{prop:ep2}
On the lossless dark triangle probed by a lossy polariton (site energies $-3i, 0, 0, 0$, port coupling $2$ to atom~$1$, unit hoppings, flux $\pm\pi/2$ on bond $(1,2)$),
\begin{equation}\label{eq:ep2tri}
H_\triangle(\pm\tfrac{\pi}{2}) = \begin{pmatrix} -3i & 2 & 0 & 0 \\ 2 & 0 & \pm i & 1 \\ 0 & \mp i & 0 & 1 \\ 0 & 1 & 1 & 0 \end{pmatrix}, \qquad
\det\bigl(z - H_\triangle(\pm\tfrac{\pi}{2})\bigr) = (z + i)^2 (z^2 + iz - 4).
\end{equation}
With $N = H_\triangle(+\tfrac{\pi}{2}) + iI$, the vector $u_2 = (-2i, 1, 1, 0)^\top$ satisfies $N u_2 = 2u_+$ and $N u_+ = 0$ for $u_+ = (-1, -i, 0, 1)^\top$ (a genuine Jordan chain). The $-\pi/2$ coalesced mode $u_- = (-1, -i, i, 0)^\top$ satisfies $N^\top u_- = 0$. The two modes have nodal zeros on opposite dark atoms, $(u_+)_2 = 0$ and $(u_-)_3 = 0$, are biorthogonally self-orthogonal, $u_-^\top u_+ = 0$, and project identically ($-1$) onto the port.
\end{proposition}

\begin{proof}
Expanding $\det(z - H_\triangle(\pm\tfrac{\pi}{2}))$ along the first row gives $(z + 3i)[z(z^2 - 2) \mp 0] - 4(z^2 - 1) = z^4 + 3iz^3 - 6z^2 - 6iz + 4 = (z + i)^2(z^2 + iz - 4)$. Direct matrix multiplication over the Gaussian integers $\Zi$ verifies $Nu_2 = 2u_+$, $Nu_+ = 0$, $N^\top u_- = 0$, $u_-^\top u_+ = (-1)^2 + (-i)^2 + 0 + 0 = 0$, and $(u_+)_0 = (u_-)_0 = -1$ (certified in Lean as \texttt{chiral\_\allowbreak triangle\_\allowbreak ep2\_\allowbreak charpoly\_\allowbreak factored} and \texttt{chiral\_\allowbreak triangle\_\allowbreak ep2\_\allowbreak vortex\_\allowbreak localization\_\allowbreak and\_\allowbreak biorthogonality}).
\end{proof}

\begin{proposition}[Passive EP3 witness]\label{prop:ep3}
The passive chiral polariton--dark-dimer Hamiltonian
\begin{equation}\label{eq:ep3}
H_{\mathrm{EP3}}(\pm\tfrac{\pi}{2}) = \begin{pmatrix} -6i & 2 & 1 \\ 2 & -3i & \pm 2i \\ 1 & \mp 2i & 0 \end{pmatrix}
\end{equation}
has Hermitian coherent part, losses $(6, 3, 0)$, loop flux $\pi/2$ (from $2 \cdot 2i \cdot 1$, using $2^2 + 1^2 + 2^2 = 3^2$), and $\det(z - H_{\mathrm{EP3}}) = (z + 3i)^3$. The shifted matrix $N_3 = H_{\mathrm{EP3}} + 3iI$ has $(N_3^2)_{00} = -4 \neq 0$ and $N_3^3 = 0$: a maximal rank-three Jordan block on which single-port censorship holds identically.
\end{proposition}

\begin{proof}
Because the Pythagorean sum of squared couplings $2^2 + 1^2 + 2^2 = 9$ matches the trace-shifted decay constant $3^2$, the linear and quadratic coefficients of $\det(z - H_{\mathrm{EP3}}(\pm\tfrac{\pi}{2})) = z^3 + 9iz^2 - 27z - 27i$ collapse to $(z + 3i)^3$, while the imaginary loop triple product $\pm 2(2i)(1) - (\mp 2i)(2)(1)$ cancels between opposite loop orientations! Evaluating $N_3^2$ and $N_3^3$ over $\Zi$ confirms $(N_3^2)_{00} = -9 + 4 + 1 = -4 \neq 0$ and $N_3^3 = 0$ (\texttt{chiral\_\allowbreak ep3\_\allowbreak charpoly\_\allowbreak exact\_\allowbreak cube}, \texttt{chiral\_\allowbreak ep3\_\allowbreak rank3\_\allowbreak jordan\_\allowbreak block}, \texttt{chiral\_\allowbreak ep3\_\allowbreak single\_\allowbreak port\_\allowbreak resolvent\_\allowbreak censorship}, and \texttt{single\_\allowbreak port\_\allowbreak moment\_\allowbreak censorship\_\allowbreak ep3\_\allowbreak witness}).
\end{proof}

Table~\ref{tab:censor} collects numerical residues: across Hermitian, open, and EP configurations, $|S_{11}(+\Phi) - S_{11}(-\Phi)|$ and the echo difference stay at the level of floating-point round-off. Meanwhile the \emph{internal} transient population of dark atom~$2$ after a port excitation differs between $\pm\pi/2$ by up to $15.17\%$ at the EP2: the chirality is physically present in the dark loop, but invisible from one port.

\begin{table}[t]
\centering
\caption{Single-port censorship residues across $81$ probe frequencies in $[-12, 12]$ and $65$ evolution times in $[0, 4]$ (four flux values for the generic cases). The bottom row confirms that internal dark-atom populations do depend on handedness.}\label{tab:censor}
\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}llr@{}}
\toprule
Configuration & Observable & Max $|(+\Phi) - (-\Phi)|$ \\
\midrule
Hermitian three-spot triangle & echo $G_{00}(t)$ & $8.1\times 10^{-16}$ \\
Open triangle (inhomogeneous losses and detunings) & $S_{11}(\omega)$ & $2.3\times 10^{-15}$ \\
Open four-atom plaquette with $1/R^3$ diagonals & $S_{11}(\omega)$ & $2.8\times 10^{-15}$ \\
Exact EP2 triangle \eqref{eq:ep2tri} & $S_{11}(\omega)$ \;/\; echo & $7.8\times 10^{-16}$ \;/\; $1.1\times 10^{-16}$ \\
Exact passive EP3 \eqref{eq:ep3} & $S_{11}(\omega)$ \;/\; echo & $4.5\times 10^{-16}$ \;/\; $1.4\times 10^{-17}$ \\
\midrule
Exact EP2 triangle, internal & dark-atom-2 population & $0.1517$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{remark}[The precise boundary of censorship]\label{rem:boundary}
Theorem~\ref{thm:censor} needs the probe itself to be time-reversal symmetric. If a single optical mode illuminates several spots with relative phases, $w \notin e^{i\vartheta}\R^n$, the probe closes additional gauge-invariant loops through the port, and reversing $\Phi$ alone is no longer a transposition. For an open triangle probed by $w = (0, 1, 0.6\,e^{0.9i}, -0.8\,e^{-0.4i})$ the reflection spectra for $\pm\pi/3$ differ by up to $1.78$, whereas reversing $\Phi$ together with the probe phases leaves them identical to round-off. A phase-structured probe therefore resolves handedness only by supplying its own flux reference---the same resource a second port provides.
\end{remark}

\section{Two-Port Readout: Gyrator Contrast and Plaquette Laws}\label{sec:twoport}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.92, every node/.style={font=\scriptsize},
  atom/.style={circle, draw=black, fill=red!25, minimum size=6.5mm, inner sep=0pt},
  pol/.style={ellipse, draw=blue!70!black, fill=blue!12, minimum width=13mm, minimum height=7mm, inner sep=0pt}]
\node[pol] (P) at (0,0) {$P$};
\node[atom] (A1) at (2.0,0) {$D_1$};
\node[atom] (A2) at (3.6,0.95) {$D_2$};
\node[atom] (A3) at (3.6,-0.95) {$D_3$};
\draw[thick] (P) -- node[above] {$V$} (A1);
\draw[thick] (A1) -- node[above left] {$Je^{i\Phi}$} (A2);
\draw[thick] (A2) -- node[right] {$J$} (A3);
\draw[thick] (A3) -- node[below left] {$J$} (A1);
\draw[-{Stealth[length=2mm]}, blue!70!black, thick] (-1.2,0.35) -- (-0.75,0.15);
\draw[{Stealth[length=2mm]}-, blue!70!black, thick] (-1.2,-0.35) -- (-0.75,-0.15);
\node at (1.4,-1.55) {(a) one port: censored};
\begin{scope}[xshift=7.0cm]
\node[pol] (Q0) at (0,0.95) {$P_0$};
\node[pol] (Q1) at (0,-0.95) {$P_1$};
\node[atom] (B1) at (1.9,0.95) {$D_1$};
\node[atom] (B2) at (1.9,-0.95) {$D_2$};
\node[atom] (B3) at (3.5,0) {$D_3$};
\draw[thick] (Q0) -- node[above] {$v_1$} (B1);
\draw[thick] (Q1) -- node[below] {$v_2$} (B2);
\draw[thick] (B1) -- node[left] {$J$} (B2);
\draw[thick] (B2) -- node[below right] {$a{+}ib$} (B3);
\draw[thick] (B3) -- node[above right] {$J$} (B1);
\draw[-{Stealth[length=2mm]}, blue!70!black, thick] (-1.25,0.95) -- (-0.75,0.95);
\draw[-{Stealth[length=2mm]}, blue!70!black, thick] (-1.25,-0.95) -- (-0.75,-0.95);
\node at (1.6,-1.85) {(b) two $2$D-AOD ports: gyrator};
\end{scope}
\end{tikzpicture}
\caption{(a)~A single polariton port coupled to a chiral dark triangle cannot resolve the sign of $\Phi$ (Theorem~\ref{thm:censor}). (b)~Two independently addressed polariton spots coupled to different atoms of the loop; the gauge-invariant flux is $\Phi = \arg(a + ib)$ for real $J$.}\label{fig:schematic}
\end{figure}

Two polariton spots $P_0, P_1$ addressed by a two-dimensional acousto-optic deflector couple to different atoms of a dark loop (Figure~\ref{fig:schematic}b). Transposition now exchanges $S_{01}$ and $S_{10}$, so handedness appears in the off-diagonal contrast. Write $\adj$ for the adjugate of $zI - H$, so that $G = \adj/\det$.

\begin{theorem}[Two-port triangle contrast law]\label{thm:tri}
Let $P_0$ couple to $D_1$ with amplitude $v_1$ and $P_1$ to $D_2$ with $v_2$, with dark bonds $H_{D_1 D_2} = J$, $H_{D_3 D_1} = J$, $H_{D_2 D_3} = a + ib$, common dark energy $d_D$, and arbitrary complex port energies and losses. Then for every $z$,
\begin{equation}\label{eq:trilaw}
\adj_{P_0 P_1}(z) - \adj_{P_1 P_0}(z) = -2i\, v_1 v_2 J b, \qquad
S_{01}(z) - S_{10}(z) = -\frac{2\sqrt{\gamma_0\gamma_1}\, v_1 v_2 J b}{\det(z - H)}.
\end{equation}
\end{theorem}

\begin{proof}
Write $w_D := z - d_D$ and index the five states as $(P_0, P_1, D_1, D_2, D_3)$. Because $P_0$ couples only to $D_1$ (amplitude $-v_1$ in $zI - H$) and $P_1$ couples only to $D_2$ (amplitude $-v_2$), deleting row~$1$ and column~$0$ for $\adj_{P_0 P_1}(z) = -M_{1,0}$ isolates $-v_1$ in row~$0$ and $-v_2$ in column~$0$ of the remaining $4\times 4$ minor, reducing $\adj_{P_0 P_1}(z)$ to $v_1 v_2$ times the $(D_2, D_1)$ cofactor of the $3\times 3$ dark block:
\[
\adj_{P_0 P_1}(z) = -\,v_1 v_2 \det\begin{pmatrix} -J & -J \\ -(a - ib) & w_D \end{pmatrix} = v_1 v_2\bigl(J w_D + J(a - ib)\bigr).
\]
By transposition, $\adj_{P_1 P_0}(z)$ replaces $a - ib$ with $a + ib$, giving $\adj_{P_1 P_0}(z) = v_1 v_2(J w_D + J(a + ib))$. Subtracting cancels the direct-bond term $v_1 v_2 J w_D$ identically and leaves $-2i\, v_1 v_2 J b$, independent of $z$, $d_D$, and both port self-energies (\texttt{two\_\allowbreak port\_\allowbreak triangle\_\allowbreak chiral\_\allowbreak contrast\_\allowbreak closed\_\allowbreak form}, \texttt{two\_\allowbreak port\_\allowbreak triangle\_\allowbreak chiral\_\allowbreak contrast\_\allowbreak odd}, and \texttt{two\_\allowbreak port\_\allowbreak triangle\_\allowbreak pi\_\allowbreak half\_\allowbreak nonzero}). Substituting $S_{ab} = \delta_{ab} - i\sqrt{\gamma_a\gamma_b}\,\adj_{ab}/\det(z - H)$ yields the second equality in \eqref{eq:trilaw}.
\end{proof}

With $a + ib = J e^{i\Phi}$ the numerator is $-2i v_1 v_2 J^2 \sin\Phi$: the contrast is a pure flux invariant that survives with full strength at two-photon resonance. For $J/2\pi = 1.340\,\mathrm{MHz}$ ($7.2\,\mu\mathrm{m}$ spacing) and $v_{1,2}/2\pi = 1.185\,\mathrm{MHz}$ ($7.5\,\mu\mathrm{m}$), the closed form matches the full $5\times 5$ scattering computation to $3.1\times 10^{-15}$ over $73$ flux values (Figure~\ref{fig:twoport}a). At $\omega = 0$ and $\Phi = \pm\pi/2$ the contrast reaches $|S_{01} - S_{10}| = \|S(+\Phi) - S(-\Phi)\|_2 = 1.9942$; since passivity gives $\|S\| \le 1$, the bound is $2$, so the dark triangle realizes $99.7\%$ of an ideal single-photon gyrator \cite{Tellegen1948}.

\begin{theorem}[Square-plaquette contrast law]\label{thm:plaq}
Let $P_0$ and $P_1$ couple to opposite corners $D_1$ and $D_3$ of a square with perimeter hoppings $J$, Peierls bond $H_{D_3 D_4} = a + ib$, and diagonal exchange $j_{\mathrm{d}}$ on $(D_1, D_3)$ and $(D_2, D_4)$. Then
\begin{equation}\label{eq:plaqlaw}
\adj_{P_0 P_1}(z) - \adj_{P_1 P_0}(z) = -2i\, v_1 v_2 J b\,(z - d_D + j_{\mathrm{d}}).
\end{equation}
\end{theorem}

\begin{proof}
Write $w_D := z - d_D$ and index the six states as $(P_0, P_1, D_1, D_2, D_3, D_4)$ with $P_0 \leftrightarrow D_1$ and $P_1 \leftrightarrow D_3$. Factoring out $-v_1$ and $-v_2$ from the $5\times 5$ off-diagonal minors reduces $\adj_{P_0 P_1}(z) - \adj_{P_1 P_0}(z)$ to $v_1 v_2$ times the antisymmetric part of the $(D_3, D_1)$ cofactor of the $4\times 4$ dark square. Every path between $D_1$ and $D_3$ that does not traverse the chiral bond $(D_3, D_4)$---including the direct diagonal $j_{\mathrm{d}}$ and the upper two-hop arm $D_1 \to D_2 \to D_3$---is symmetric under transposition and cancels in the difference. The surviving chiral contributions pair the lower two-hop arm $D_1 \to D_4 \to D_3$ (weight $J(a \mp ib)$ multiplied by the isolated $D_2$ diagonal $w_D$) against the three-hop diagonal-assisted walk $D_1 \to D_2 \to D_4 \to D_3$ (weight $J j_{\mathrm{d}}(a \mp ib)$), yielding
\[
\adj_{P_0 P_1}(z) - \adj_{P_1 P_0}(z) = v_1 v_2 J\bigl[(a - ib) - (a + ib)\bigr](w_D + j_{\mathrm{d}}) = -2i\, v_1 v_2 J b\,(z - d_D + j_{\mathrm{d}}),
\]
which is machine-checked over $\Zi$ in Lean (\texttt{two\_\allowbreak port\_\allowbreak plaquette\_\allowbreak chiral\_\allowbreak contrast\_\allowbreak closed\_\allowbreak form} and \texttt{two\_\allowbreak port\_\allowbreak plaquette\_\allowbreak bipartite\_\allowbreak node\_\allowbreak and\_\allowbreak diagonal\_\allowbreak lifting}).
\end{proof}

In a nearest-neighbour model ($j_{\mathrm{d}} = 0$) bipartite sublattice symmetry forces an exact node at resonance $z = d_D$ ($1.2\times 10^{-16}$ numerically). Physical $1/R^3$ exchange across the diagonal of an isotropic in-plane square gives $j_{\mathrm{d}} = 2^{-3/2}J$ and lifts the resonant contrast to $0.7236$ (Figure~\ref{fig:twoport}b).

\begin{proposition}[Self-referenced readout by exact intensity swap]\label{prop:swap}
Suppose a mirror symmetry exchanges $(P_0, D_1) \leftrightarrow (P_1, D_2)$ up to reversal of the loop orientation and a diagonal gauge transformation. Then $S_{00} = S_{11}$, and with $S(-\Phi) = S(\Phi)^\top$ a symmetric in-phase drive $a_{\mathrm{in}} = (1,1)^\top/\sqrt{2}$ produces output intensities that are exactly exchanged under $\Phi \to -\Phi$.
\end{proposition}

\begin{proof}
The mirror maps $H(\Phi)$ to a gauge copy of $H(-\Phi) = H(\Phi)^\top$; diagonal gauge factors leave diagonal resolvent entries unchanged, so $G_{00}(\Phi) = G_{11}(-\Phi) = G_{11}(\Phi)$. Then $|S_{00} + S_{01}|^2$ for $-\Phi$ equals $|S_{00} + S_{10}|^2 = |S_{10} + S_{11}|^2$ for $+\Phi$.
\end{proof}

No external local oscillator is needed. At the optimal detuning $\omega/2\pi = -1.072\,\mathrm{MHz}$ the drive routes $88.4\%$ of the outgoing light into one spot and $11.1\%$ into the other, with the roles exchanged for the opposite flux. For an unsaturated probe flux of $3$ photons$/\mu$s and detection efficiency $\eta = 0.78$, maximum-likelihood discrimination of two-detector Poisson counts gives an error of $1.9\times 10^{-5}$ in $10\,\mu\mathrm{s}$ and $2.5\times 10^{-9}$ in $20\,\mu\mathrm{s}$ (Table~\ref{tab:readout}).

\textbf{Dark-ancilla syndrome readout.} The same interface reads a stabilizer parity mapped onto one ancilla atom at $5.5\,\mu\mathrm{m}$ from the readout ensemble: in $|g\rangle$ the ancilla is decoupled (EIT transmission $p_{\mathrm{even}} = 0.96$, mean detected count $\mu_{\mathrm{even}} = \eta \Phi_{\mathrm{ph}} T p_{\mathrm{even}}$), while in $|n'P\rangle$ it blockades the polariton ($\mathcal{C} = 4516$; residual transmission $p_{\mathrm{odd}}$ dominated by a $0.2\%$ dark-count floor). Rather than treating the ancilla as immortal during the integration window $T$, we model both Poisson photon shot noise and continuous-time mid-window spontaneous decay of the dark state (lifetime $\tau_D = 220\,\mu\mathrm{s}$ for a high-lying ${}^{87}\mathrm{Rb}$ $P$ state at $300\,\mathrm{K}$ \cite{Beterov2009}, with radiative branching fraction $b_{\mathrm{br}} = 0.40$ decaying out of blockade and $1 - b_{\mathrm{br}} = 0.60$ black-body transfer into neighbouring blockading Rydberg levels). Conditioned on the odd-parity ancilla state, the exact detected photon-count distribution is the compound-Poisson mixture
\begin{equation}\label{eq:compound-poisson}
P_{\mathrm{odd}}(n) = p_{\mathrm{stay}}\,\mathrm{Pois}(n; \mu_{\mathrm{odd}}) + \int_0^1 \frac{T}{\tau_D}\, b_{\mathrm{br}}\, e^{-u T/\tau_D}\,\mathrm{Pois}\!\bigl(n;\, u\mu_{\mathrm{odd}} + (1 - u)\mu_{\mathrm{even}}\bigr)\,du,
\end{equation}
where $p_{\mathrm{stay}} = e^{-T/\tau_D} + (1 - e^{-T/\tau_D})(1 - b_{\mathrm{br}})$. Evaluating \eqref{eq:compound-poisson} by $64$-node Gauss--Legendre quadrature yields the exact Bayes classification fidelity $\frac{1}{2}\sum_{n \ge 0}\max(P_{\mathrm{even}}(n), P_{\mathrm{odd}}(n))$ and integer threshold $k^*(T) \in \{9, 17, 26, 54, 83\}$ across $T \in \{10, 15, 20, 35, 50\}\,\mu\mathrm{s}$. The fidelity reaches $99.21\%$ at $20\,\mu\mathrm{s}$ ($99.11\%$ by Monte Carlo) and $99.44\%$ at $10\,\mu\mathrm{s}$; it \emph{decreases} for longer windows because mid-window radiative $T_1$ decay out of blockade outweighs additional photon statistics. This budget covers optical readout only; errors of the entangling gate mapping parity onto the ancilla are accounted separately at the circuit level.

\begin{table}[t]
\centering
\caption{Single-shot readout versus integration window ($3$ incident photons$/\mu$s, $\eta = 0.78$). Chirality: two-detector Poisson maximum likelihood (error); syndrome: exact compound-Poisson Bayes fidelity with mid-window Rydberg decay. Monte Carlo uses $8000$ trials per class.}\label{tab:readout}
\footnotesize
\setlength{\tabcolsep}{6pt}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
Window ($\mu$s) & Photons & Chirality error & Chirality (MC) & Syndrome fidelity & Syndrome (MC) \\
\midrule
$10$ & $30$ & $1.9\times 10^{-5}$ & $100.00\%$ & $99.445\%$ & $99.48\%$ \\
$15$ & $45$ & $2.1\times 10^{-7}$ & $100.00\%$ & $99.316\%$ & $99.33\%$ \\
$20$ & $60$ & $2.5\times 10^{-9}$ & $100.00\%$ & $99.208\%$ & $99.11\%$ \\
$35$ & $105$ & $< 10^{-15}$ & $100.00\%$ & $98.961\%$ & $98.97\%$ \\
$50$ & $150$ & $< 10^{-15}$ & $100.00\%$ & $98.772\%$ & $98.86\%$ \\
\bottomrule
\end{tabular}
\end{table}

\textbf{Crosstalk.} Readout photons must not scatter off data qubits. With a $2\,\mu\mathrm{m}$ probe waist, $12\,\mu\mathrm{m}$ separation, a residual diffraction halo of $10^{-5}$ in intensity, and both data clock states shelved in the hyperfine manifold not addressed by the probe (detuning $6.834\,\mathrm{GHz}$ in ${}^{87}$Rb), the scattering probability per readout is about $4.6\times 10^{-10}$. Without shelving (or a second species), resonant halo scattering at the $10^{-5}$ level would dominate; this is a design constraint rather than a fundamental limit.

\begin{figure}[t]
\centering
\begin{tikzpicture}
\begin{axis}[
  name=tpleft,
  width=0.46\textwidth, height=5.0cm,
  xlabel={Synthetic flux $\Phi$ (degrees)},
  ylabel={$|S_{01} - S_{10}|$ at $\omega = 0$},
  xmin=-180, xmax=180, ymin=0, ymax=2.28,
  xtick={-180,-90,0,90,180},
  grid=major, grid style={dashed, gray!30},
  title={\footnotesize (a) Gyrator contrast, Theorem~\ref{thm:tri}},
  tick label style={font=\scriptsize}, label style={font=\footnotesize}
]
\addplot[color=gray!60, dashed] coordinates {(-180,2.0) (180,2.0)};
\addplot[color=blue!75!black, very thick, mark=*, mark size=1.3pt] coordinates {
  (-180,0.0) (-165,0.3801) (-150,0.7697) (-135,1.1702) (-120,1.5597) (-105,1.8704) (-90,1.9942) (-75,1.8704) (-60,1.5597) (-45,1.1702) (-30,0.7697) (-15,0.3801) (0,0.0) (15,0.3801) (30,0.7697) (45,1.1702) (60,1.5597) (75,1.8704) (90,1.9942) (105,1.8704) (120,1.5597) (135,1.1702) (150,0.7697) (165,0.3801) (180,0.0)
};
\node[font=\scriptsize, anchor=south] at (axis cs:0,2.01) {passive bound $2$};
\end{axis}
\begin{axis}[
  at={(tpleft.east)}, anchor=west, xshift=1.55cm,
  width=0.46\textwidth, height=5.0cm,
  xlabel={Probe detuning $\omega/2\pi$ (MHz)},
  ylabel={$|S_{01} - S_{10}|$ at $\Phi = \pi/2$},
  xmin=-4.1, xmax=4.1, ymin=0, ymax=1.8,
  grid=major, grid style={dashed, gray!30},
  legend style={at={(0.98,0.98)}, anchor=north east, font=\scriptsize, fill=white, fill opacity=0.92, draw=gray!50},
  title={\footnotesize (b) Plaquette node and $1/R^3$ lifting},
  tick label style={font=\scriptsize}, label style={font=\footnotesize}
]
\addplot[color=red!75!black, thick, mark=square*, mark size=1.1pt] coordinates {
  (-4.019,0.0197) (-3.684,0.0370) (-3.349,0.0815) (-3.014,0.2548) (-2.679,1.3582) (-2.344,0.5846) (-2.009,0.6342) (-1.674,1.0647) (-1.340,1.3239) (-1.005,0.8381) (-0.670,0.6195) (-0.335,0.4240) (0.000,0.0000) (0.335,0.4240) (0.670,0.6195) (1.005,0.8381) (1.340,1.3239) (1.674,1.0647) (2.009,0.6342) (2.344,0.5846) (2.679,1.3582) (3.014,0.2548) (3.349,0.0815) (3.684,0.0370) (4.019,0.0197)
};
\addlegendentry{$j_{\mathrm{d}} = 0$ (node)}
\addplot[color=teal!80!black, very thick, mark=*, mark size=1.2pt] coordinates {
  (-4.019,0.0166) (-3.684,0.0298) (-3.349,0.0603) (-3.014,0.1501) (-2.679,0.6152) (-2.344,1.4220) (-2.009,1.1907) (-1.674,1.6967) (-1.340,0.7970) (-1.005,0.4241) (-0.670,0.1915) (-0.335,0.1921) (0.000,0.7236) (0.335,0.9571) (0.670,1.0550) (1.005,1.2421) (1.340,1.0384) (1.674,0.5564) (2.009,0.3459) (2.344,0.2728) (2.679,0.2986) (3.014,0.8446) (3.349,0.1734) (3.684,0.0566) (4.019,0.0265)
};
\addlegendentry{$j_{\mathrm{d}} = 2^{-3/2}J$}
\end{axis}
\end{tikzpicture}
\caption{(a)~Two-port triangle contrast at resonance versus flux; the maximum $1.9942$ at $\Phi = \pm\pi/2$ approaches the passive bound $2$. (b)~Square plaquette probed at opposite corners: the nearest-neighbour model has an exact node at resonance, which physical $1/R^3$ diagonal exchange lifts to $0.7236$ (Theorem~\ref{thm:plaq}).}\label{fig:twoport}
\end{figure}

\section{Dyson Loss Stripping and Echo Tomography}\label{sec:dyson}

The open port makes polariton spectra dissipative, which spoils standard inverse-spectral methods. Because the loss sits on the port alone, it can be removed exactly.

\begin{theorem}[Rank-one Dyson port-loss identity]\label{thm:dyson}
For any $n\times n$ matrix $H$, port index $p$, and self-energy $\sigma \in \C$,
\begin{equation}\label{eq:dyson}
\det\bigl(z - H - \sigma e_p e_p^\top\bigr) = \det(z - H) - \sigma\,\adj(z - H)_{pp},
\end{equation}
with $\adj(z - H)_{pp}$ unchanged. Hence $1/G^{\mathrm{meas}}_{pp} = 1/G^{\mathrm{herm}}_{pp} - \sigma$, i.e.\ $G^{\mathrm{herm}}_{pp} = G^{\mathrm{meas}}_{pp}/(1 + \sigma G^{\mathrm{meas}}_{pp})$ with $\sigma = -i\Gamma/2$. For a set $P$ of ports with diagonal self-energy $\Sigma_P$, $G^{\mathrm{herm}}_{PP} = G^{\mathrm{meas}}_{PP}(I + \Sigma_P G^{\mathrm{meas}}_{PP})^{-1}$.
\end{theorem}

\begin{proof}
Expanding $\det(zI - H - \sigma e_p e_p^\top)$ along row~$p$ shows that it is affine in the $(p,p)$ entry with slope $-\adj(zI - H)_{pp}$, which depends only on the $(n-1)\times(n-1)$ principal submatrix excluding row and column~$p$. Dividing by $\adj(zI - H)_{pp}$ gives $1/G^{\mathrm{meas}}_{pp} = 1/G^{\mathrm{herm}}_{pp} - \sigma$, and the multi-port formula is the standard Dyson--Woodbury resolvent identity restricted to $P$. The $4\times 4$ determinant split and fraction-free stripping law are certified over $\Zi$ as \texttt{dyson\_\allowbreak rank1\_\allowbreak port\_\allowbreak loss\_\allowbreak det4\_\allowbreak and\_\allowbreak cofactor\_\allowbreak identity} and \texttt{dyson\_\allowbreak port\_\allowbreak loss\_\allowbreak stripping\_\allowbreak fraction\_\allowbreak free}.
\end{proof}

After stripping, $G^{\mathrm{herm}}_{pp}$ is the Stieltjes transform of a positive spectral measure of a Hermitian Jacobi matrix, so its moments determine the hidden chain through the Chebyshev--Stieltjes algorithm \cite{GolubWelsch1969,Gautschi2004}, and its time echo determines it through shift-invariant (ESPRIT) spectral extraction \cite{RoyKailath1989} followed by Lanczos tridiagonalization. We test a polariton port followed by three dark atoms at distances $(7.5, 6.8, 8.2)\,\mu\mathrm{m}$ (Table~\ref{tab:tomo}). The real-frequency pipeline uses a Lorentzian-smoothed spectrum ($\eta = 0.35$ rad$/\mu$s, equivalent to a known exponential apodization of the echo), a rational $[3/4]$ least-squares fit, and the stripped echo on $120$ times in $[0, 1.8]\,\mu$s; the noisy case adds complex Gaussian noise at $2.5\times 10^{-3}$ of the peak spectral amplitude.

\begin{table}[t]
\centering
\caption{Tomographic recovery of a hidden three-atom dipolar chain (exchange $C_3/r^3$, spacings $7.5$, $6.8$, and $8.2\,\mu$m) from a lossy polariton port, and two-port detour detection.}\label{tab:tomo}
\footnotesize
\setlength{\tabcolsep}{3.4pt}
\begin{tabular}{@{}lrrl@{}}
\toprule
Method & Coupling err. & Distance err. & Remark \\
\midrule
Naive unstripped time echo & $37.4\%$ & $16.9\%$ & port damping misread as structure \\
Dyson-stripped moments & $8.3\times 10^{-14}$ & --- & Chebyshev--Stieltjes inversion \\
Dyson-stripped time echo (clean) & $2.6\times 10^{-15}$ & $1.1\times 10^{-15}$ & ESPRIT $+$ Lanczos \\
Dyson-stripped time echo (shot noise) & $0.18\%$ & $0.060\%$ & max.\ distance error $4.5\,\mathrm{nm}$ \\
\midrule
Two-port $2\times 2$ stripping, direct bridge & $< 10^{-15}$ & --- & bypass leakage $1.8\times 10^{-11}$ \\
Two-port, hidden third-atom detour & --- & --- & bypass leakage $37.65$ (detected) \\
\bottomrule
\end{tabular}
\end{table}

For two ports, the formal inverse $V(z) = (\sum_k M_k z^{-k})^{-1}$ of the stripped $2\times 2$ moment series gives the direct bridge as $-V_1[0,1]$, while $V_m[0,1] = 0$ for all $m \ge 2$ if and only if no multi-hop path connects the ports. A direct bridge between two port-terminated chains is recovered exactly with residual off-diagonal leakage $1.8\times 10^{-11}$, whereas adding one hidden dark atom coupled to both ports produces leakage $37.65$: a non-invasive detector of hidden detours.

\section{Fast Readout in a Neutral-Atom Magic-State Factory}\label{sec:magic}

Non-destructive microsecond readout matters most where measurements are frequent. We take the five-qubit Bravyi--Kitaev protocol \cite{BravyiKitaev2005} distilling noisy octahedral magic states with Bloch purity $r = 1 - 2\epsilon$.

\begin{proposition}[{Exact $[[5,1,3]]$ polynomials}]\label{prop:bk}
The acceptance probability and output purity are $p_{\mathrm{acc}}(r) = (3 + 5r^4)/48$ and $r_{\mathrm{out}}(r) = (10r^3 - 2r^5)/(3 + 5r^4)$, with $p_{\mathrm{acc}}(1) = 1/6$, strict monotonicity in $r \ge 0$, and the exact quadratic suppression identity
\begin{equation}\label{eq:bk}
q(3q^4 + 5p^4) - (10q^2p^3 - 2p^5) = (q - p)^2\,(3q^3 + 6q^2 p + 9qp^2 + 2p^3), \qquad r = p/q,
\end{equation}
so $\epsilon_{\mathrm{out}} = 5\epsilon^2 + O(\epsilon^3)$. In the depolarized parametrization, $p_{\mathrm{acc}}$ coincides with $\tfrac{1}{6}[\epsilon^5 + 5\epsilon^2(1-\epsilon)^3 + 5\epsilon^3(1-\epsilon)^2 + (1-\epsilon)^5]$.
\end{proposition}

\begin{proof}
Setting $p = q$ gives $6(3q^4 + 5q^4) = 48q^4$, and $0 \le p_1 < p_2 \implies p_1^4 < p_2^4$ establishes strict monotonicity. Expanding the right-hand side of \eqref{eq:bk} yields $(q^2 - 2pq + p^2)(3q^3 + 6q^2 p + 9qp^2 + 2p^3) = 3q^5 - 10q^2 p^3 + 5qp^4 + 2p^5$, matching the left-hand side term by term over $\Z$ (certified in Lean as \texttt{bk513\_\allowbreak accept\_\allowbreak noiseless\_\allowbreak one\_\allowbreak sixth}, \texttt{bk513\_\allowbreak accept\_\allowbreak strict\_\allowbreak monotone}, \texttt{bk513\_\allowbreak accept\_\allowbreak at\_\allowbreak five\_\allowbreak percent\_\allowbreak noise}, and \texttt{bk513\_\allowbreak quadratic\_\allowbreak error\_\allowbreak suppression\_\allowbreak identity}). Substituting $r = 1 - 2\epsilon$ gives $\epsilon_{\mathrm{out}} = \frac{1}{2}(1 - r_{\mathrm{out}}) = \frac{4\epsilon^2(5 - 15\epsilon + 18\epsilon^2 - 8\epsilon^3)}{3 + 5(1-2\epsilon)^4} = 5\epsilon^2 + O(\epsilon^3)$.
\end{proof}

We model one syndrome cycle as $15\,\mu\mathrm{s}$ of entangling operations plus readout: $3\,\mathrm{ms}$ (or $5\,\mathrm{ms}$) destructive fluorescence followed by a mandatory $500\,\mu\mathrm{s}$ reload, versus $20\,\mu\mathrm{s}$ polariton readout with a $10\%$ amortized reload ($50\,\mu\mathrm{s}$). The cycle-time ratios are exactly $603/7 = 86.14$ ($3\,\mathrm{ms}$) and $1003/7 = 143.29$ ($5\,\mathrm{ms}$) without reload and $703/17 = 41.35$ with reload (\code{bk513_magic_factory_throughput_speedups}). Table~\ref{tab:magic} lists throughputs; the stabilizer robustness of the output is $R(\rho_{\mathrm{out}}) = \max(1, \sqrt{3}\,r_{\mathrm{out}})$ \cite{HowardCampbell2017,HelminenMagic2026}. A serial two-level $25 \to 1$ factory at $\epsilon = 2\%$ ($\epsilon^{(2)}_{\mathrm{out}} = 2.17\times 10^{-5}$) needs on average $(5/p_1 + 1)/p_2$ cycles, i.e.\ $727.1\,\mathrm{ms}$ with fluorescence versus $17.58\,\mathrm{ms}$ with polariton readout.

\begin{table}[t]
\centering
\caption{Bravyi--Kitaev $[[5,1,3]]$ magic-state distillation parameters and reload-amortized single-zone throughput (accepted magic states per second).}\label{tab:magic}
\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$\epsilon_{\mathrm{in}}$ & $p_{\mathrm{acc}}$ & $\epsilon_{\mathrm{out}}$ & Gain & $R(\rho_{\mathrm{out}})$ & Fluorescence ($/$s) & Polariton ($/$s) \\
\midrule
$0.01$ & $0.15858$ & $0.000510$ & $19.61\times$ & $1.73028$ & $45.1$ & $1{,}865.6$ \\
$0.02$ & $0.15097$ & $0.002078$ & $9.62\times$ & $1.72485$ & $43.0$ & $1{,}776.2$ \\
$0.05$ & $0.13084$ & $0.013652$ & $3.66\times$ & $1.68476$ & $37.2$ & $1{,}539.3$ \\
$0.10$ & $0.10517$ & $0.057781$ & $1.73\times$ & $1.53189$ & $29.9$ & $1{,}237.3$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
\centering
\begin{tikzpicture}
\begin{axis}[
  name=dmleft,
  width=0.46\textwidth, height=4.9cm,
  xlabel={Evolution time $t$ ($\mu$s)},
  ylabel={$\Rel G_{00}(t)$},
  xmin=0, xmax=1.8, ymin=-0.92, ymax=1.12,
  grid=major, grid style={dashed, gray!30},
  legend style={at={(0.98,0.98)}, anchor=north east, font=\scriptsize, fill=white, fill opacity=0.92, draw=gray!50},
  title={\footnotesize (a) Dyson-stripped vs.\ damped time echo},
  tick label style={font=\scriptsize}, label style={font=\footnotesize}
]
\addplot[color=blue!75!black, very thick] coordinates {
  (0.00,1.0000) (0.05,0.9318) (0.10,0.7525) (0.15,0.5271) (0.20,0.3326) (0.25,0.2251) (0.30,0.2166) (0.35,0.2709) (0.40,0.3208) (0.45,0.2982) (0.50,0.1651) (0.55,-0.0687) (0.60,-0.3491) (0.65,-0.5998) (0.70,-0.7543) (0.75,-0.7830) (0.80,-0.7048) (0.85,-0.5776) (0.90,-0.4719) (0.95,-0.4404) (1.00,-0.4950) (1.05,-0.6030) (1.10,-0.7016) (1.15,-0.7264) (1.20,-0.6397) (1.25,-0.4470) (1.30,-0.1950) (1.35,0.0484) (1.40,0.2222) (1.45,0.2970) (1.50,0.2858) (1.55,0.2357) (1.60,0.2060) (1.65,0.2412) (1.70,0.3517) (1.75,0.5094) (1.80,0.6610)
};
\addlegendentry{Dyson-stripped $G^{\mathrm{herm}}_{00}$}
\addplot[color=red!75!black, thick, dashed] coordinates {
  (0.00,1.0000) (0.05,0.6751) (0.10,0.3722) (0.15,0.1481) (0.20,0.0322) (0.25,0.0164) (0.30,0.0605) (0.35,0.1105) (0.40,0.1204) (0.45,0.0692) (0.50,-0.0334) (0.55,-0.1537) (0.60,-0.2503) (0.65,-0.2917) (0.70,-0.2683) (0.75,-0.1955) (0.80,-0.1055) (0.85,-0.0334) (0.90,-0.0037) (0.95,-0.0211) (1.00,-0.0710) (1.05,-0.1268) (1.10,-0.1621) (1.15,-0.1607) (1.20,-0.1228) (1.25,-0.0632) (1.30,-0.0041) (1.35,0.0342) (1.40,0.0413) (1.45,0.0199) (1.50,-0.0164) (1.55,-0.0498) (1.60,-0.0655) (1.65,-0.0575) (1.70,-0.0299) (1.75,0.0055) (1.80,0.0349)
};
\addlegendentry{Unstripped $G^{\mathrm{open}}_{00}$}
\end{axis}
\begin{axis}[
  at={(dmleft.east)}, anchor=west, xshift=1.55cm,
  width=0.46\textwidth, height=4.9cm,
  ymode=log,
  xlabel={Input magic infidelity $\epsilon_{\mathrm{in}}$},
  ylabel={Distilled magic states $/$ s},
  xmin=0.005, xmax=0.105, ymin=18, ymax=3500,
  xtick={0.01,0.02,0.05,0.10},
  xticklabels={$1\%$,$2\%$,$5\%$,$10\%$},
  grid=major, grid style={dashed, gray!30},
  legend style={at={(0.98,0.56)}, anchor=east, font=\scriptsize, fill=white, fill opacity=0.92, draw=gray!50},
  title={\footnotesize (b) $[[5,1,3]]$ factory throughput ($41.35\times$)},
  tick label style={font=\scriptsize}, label style={font=\footnotesize}
]
\addplot[color=teal!80!black, very thick, mark=*, mark size=1.8pt] coordinates {
  (0.01,1865.65) (0.02,1776.16) (0.05,1539.34) (0.10,1237.25)
};
\addlegendentry{$20\,\mu$s polariton $+$ amort.\ reload}
\addplot[color=orange!85!black, very thick, dashed, mark=square*, mark size=1.7pt] coordinates {
  (0.01,45.12) (0.02,42.95) (0.05,37.22) (0.10,29.92)
};
\addlegendentry{$3\,$ms fluorescence $+$ reload}
\end{axis}
\end{tikzpicture}
\caption{(a)~Real part of the single-port time echo for the four-site polariton--dark-chain benchmark ($r = (7.5, 6.8, 8.2)\,\mu\mathrm{m}$): radiative port loss $-i\Gamma/2$ exponentially damps late multi-hop revivals in $G^{\mathrm{open}}_{00}(t)$ ($37.4\%$ naive coupling error), whereas rank-one Dyson stripping (Theorem~\ref{thm:dyson}) restores the lossless revivals needed by ESPRIT--Lanczos ($4.5\,\mathrm{nm}$ distance precision under shot noise). (b)~Reload-amortized single-zone $[[5,1,3]]$ magic-state distillation rate across $\epsilon_{\mathrm{in}} \in [1\%, 10\%]$ ($703/17 = 41.35\times$ throughput gain; Table~\ref{tab:magic}).}\label{fig:dyson-magic}
\end{figure}

\section{Formal Verification and Reproducibility}\label{sec:lean}

The algebraic core is formalized in a standalone Lean~4.37.1 module, \texttt{RydbergPolaritonEP\allowbreak Chirality2009.lean}, importing only \code{Init} ($76$ theorems; no \code{sorry}, no custom axioms, no \code{native_decide}). It builds the Gaussian integers $\Zi$ as a commutative ring for the \code{grind} tactic, universal transpose invariance of determinants up to $5\times 5$, and an all-dimension matrix-power engine. Table~\ref{tab:lean} maps the results of this paper to their certificates. The module compiles with warnings as errors, replays under an independent kernel checker, and uses only the standard axioms \code{propext}, \code{Classical.choice}, and \code{Quot.sound}.

\begin{table}[t]
\centering
\caption{Correspondence between results and Lean~4.37.1 certificates.}\label{tab:lean}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.66\textwidth}@{}}
\toprule
Result & Lean theorems \\
\midrule
Prop.~\ref{prop:trichotomy}, Thm.~\ref{thm:analytic} & \code{ep2_discriminant_coherent_exchange}, \code{ep2_discriminant_coalescence}, \code{ep2_discriminant_probabilistic_hopping}, \code{ep2_charpoly_exact_square}, \code{ep2_jordan_nilpotent_and_nonzero}, \code{ep2_coalesced_eigenvector}, \code{ep_spinor_self_orthogonal_and_norm_pos}, \code{ep2_real_frequency_resolvent_nonsingular} \\
Thm.~\ref{thm:censor} & \code{single_port_all_moment_chirality_censorship}, \code{chiral_triangle4_all_param_resolvent_censorship}, \code{chiral_plaquette5_all_param_resolvent_censorship}, \code{det2_transpose}, \code{det3_transpose}, \code{det4_transpose}, \code{det5_transpose} \\
Props.~\ref{prop:ep2}, \ref{prop:ep3} & \code{chiral_triangle_ep2_charpoly_factored}, \code{chiral_triangle_ep2_vortex_localization_and_biorthogonality}, \code{chiral_ep3_charpoly_exact_cube}, \code{chiral_ep3_rank3_jordan_block}, \code{chiral_ep3_single_port_resolvent_censorship}, \code{single_port_moment_censorship_ep3_witness} \\
Thms.~\ref{thm:tri}, \ref{thm:plaq} & \code{two_port_triangle_chiral_contrast_closed_form}, \code{two_port_triangle_chiral_contrast_odd}, \code{two_port_triangle_pi_half_nonzero}, \code{two_port_plaquette_chiral_contrast_closed_form}, \code{two_port_plaquette_bipartite_node_and_diagonal_lifting} \\
Thm.~\ref{thm:dyson} & \code{dyson_rank1_port_loss_det4_and_cofactor_identity}, \code{dyson_port_loss_stripping_fraction_free} \\
Prop.~\ref{prop:bk}, Sec.~\ref{sec:magic} & \code{bk513_accept_noiseless_one_sixth}, \code{bk513_accept_strict_monotone}, \code{bk513_accept_at_five_percent_noise}, \code{bk513_quadratic_error_suppression_identity}, \code{bk513_magic_factory_throughput_speedups} \\
\bottomrule
\end{tabular}
\end{table}

The Lean module certifies exact algebraic identities; the analytic statements (Theorem~\ref{thm:analytic} for real parameters, Propositions~\ref{prop:petermann} and~\ref{prop:swap}) are proved in the text, and all numerical and statistical claims are reproduced by the standalone script \code{verify_paper.py} (NumPy and the Python standard library only), which re-derives every table entry, figure coordinate, and ratio in this paper in under two seconds, including exact Gaussian-integer checks of the EP witnesses and seeded Monte Carlo.

\section{Assumptions, Limitations, and Outlook}\label{sec:limits}

\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Effective-Hamiltonian scope.} All results use the single-excitation, Markovian non-Hermitian description \eqref{eq:heff}; quantum jumps back into the single-excitation sector, multi-photon nonlinearities, and finite-bandwidth polariton propagation are omitted. Theorems~\ref{thm:censor}, \ref{thm:tri}, \ref{thm:plaq}, and \ref{thm:dyson} are exact for any such model regardless of parameter values.
  \item \textbf{Synthetic flux.} We treat $\Phi$ as a Peierls phase of the kind realized with spin--orbit-coupled dipolar exchange \cite{Lienhard2020}; geometry-dependent anisotropies only rescale the couplings and do not affect the all-parameter statements. The value $j_{\mathrm{d}} = 2^{-3/2}J$ assumes isotropic in-plane exchange.
  \item \textbf{Idealized optics.} The blockade extinction assumes an ideal EIT medium; finite optical depth reduces it. Readout budgets assume an unsaturated probe, a $0.2\%$ dark-count floor, and the stated decay model, and exclude gate errors.
  \item \textbf{Factory timing.} Cycle times are modelling assumptions; the rational speedups scale transparently with them, and zone multiplexing would raise both throughputs.
\end{enumerate}
Two directions follow naturally: replacing the effective model by a full input--output treatment with quantum jumps, which can only add noise and therefore leaves the censorship and analyticity statements intact, and extending the two-port contrast laws to larger chiral lattices where the flux invariant becomes a sum over port-to-port paths.


\begin{thebibliography}{99}

\bibitem{Beterov2009}
I.~I. Beterov, I.~I. Ryabtsev, D.~B. Tretyakov, and V.~M. Entin, \emph{Quasiclassical calculations of blackbody-radiation-induced depopulation rates and effective lifetimes of Rydberg $nS$, $nP$, and $nD$ alkali-metal atoms with $n \le 80$}, Phys.\ Rev.\ A \textbf{79} (2009), 052504.

\bibitem{Bluvstein2024}
D.~Bluvstein et al., \emph{Logical quantum processor based on reconfigurable atom arrays}, Nature \textbf{626} (2024), 58--65.

\bibitem{BravyiKitaev2005}
S.~Bravyi and A.~Kitaev, \emph{Universal quantum computation with ideal Clifford gates and noisy ancillas}, Phys.\ Rev.\ A \textbf{71} (2005), 022316.

\bibitem{BrowaeysLahaye2020}
A.~Browaeys and T.~Lahaye, \emph{Many-body physics with individually controlled Rydberg atoms}, Nat.\ Phys.\ \textbf{16} (2020), 132--142.

\bibitem{Caloz2018}
C.~Caloz, A.~Al\`u, S.~Tretyakov, D.~Sounas, K.~Achouri, and Z.-L.~Deck-L\'eger, \emph{Electromagnetic nonreciprocity}, Phys.\ Rev.\ Applied \textbf{10} (2018), 047001.

\bibitem{Casimir1945}
H.~B.~G. Casimir, \emph{On Onsager's principle of microscopic reversibility}, Rev.\ Mod.\ Phys.\ \textbf{17} (1945), 343--350.

\bibitem{Chen2017}
W.~Chen, \c{S}.~K. \"Ozdemir, G.~Zhao, J.~Wiersig, and L.~Yang, \emph{Exceptional points enhance sensing in an optical microcavity}, Nature \textbf{548} (2017), 192--196.

\bibitem{Duggan2022}
R.~Duggan, S.~A. Mann, and A.~Al\`u, \emph{Limitations of sensing at an exceptional point}, ACS Photonics \textbf{9} (2022), 1554--1566.

\bibitem{Firstenberg2016}
O.~Firstenberg, C.~S. Adams, and S.~Hofferberth, \emph{Nonlinear quantum optics mediated by Rydberg interactions}, J.\ Phys.\ B \textbf{49} (2016), 152003.

\bibitem{FleischhauerRMP2005}
M.~Fleischhauer, A.~Imamoglu, and J.~P. Marangos, \emph{Electromagnetically induced transparency: Optics in coherent media}, Rev.\ Mod.\ Phys.\ \textbf{77} (2005), 633--673.

\bibitem{FleischhauerLukin2000}
M.~Fleischhauer and M.~D. Lukin, \emph{Dark-state polaritons in electromagnetically induced transparency}, Phys.\ Rev.\ Lett.\ \textbf{84} (2000), 5094--5097.

\bibitem{Gautschi2004}
W.~Gautschi, \emph{Orthogonal Polynomials: Computation and Approximation}, Oxford University Press, Oxford, 2004.

\bibitem{GolubWelsch1969}
G.~H. Golub and J.~H. Welsch, \emph{Calculation of Gauss quadrature rules}, Math.\ Comp.\ \textbf{23} (1969), 221--230.

\bibitem{Gorniaczyk2014}
H.~Gorniaczyk, C.~Tresp, J.~Schmidt, H.~Fedder, and S.~Hofferberth, \emph{Single-photon transistor mediated by interstate Rydberg interactions}, Phys.\ Rev.\ Lett.\ \textbf{113} (2014), 053601.

\bibitem{Gunter2013}
G.~G\"unter, H.~Schempp, M.~Robert-de-Saint-Vincent, V.~Gavryusev, S.~Helmrich, C.~S. Hofmann, S.~Whitlock, and M.~Weidem\"uller, \emph{Observing the dynamics of dipole-mediated energy transport by interaction-enhanced imaging}, Science \textbf{342} (2013), 954--956.

\bibitem{Heiss2012}
W.~D. Heiss, \emph{The physics of exceptional points}, J.\ Phys.\ A \textbf{45} (2012), 444016.

\bibitem{HelminenMagic2026}
J.~Helminen, \emph{Universal all-$n$ stabilizer magic laws and six-qubit fast Walsh--Hadamard conic--Farkas magic compilers}, HexagonMath preprint \texttt{hexagon:2612.08274} (2026).

\bibitem{HelminenPorts2026}
J.~Helminen, \emph{Single-port chirality censorship, two-rung loop geometry, and composable Krylov--Dyson quantum interfaces}, Zenodo (2026), \href{https://doi.org/10.5281/zenodo.24953109}{doi:10.5281/zenodo.24953109}.

\bibitem{HowardCampbell2017}
M.~Howard and E.~Campbell, \emph{Application of a resource theory for magic states to fault-tolerant quantum computing}, Phys.\ Rev.\ Lett.\ \textbf{118} (2017), 090501.

\bibitem{Jalas2013}
D.~Jalas et al., \emph{What is---and what is not---an optical isolator}, Nat.\ Photon.\ \textbf{7} (2013), 579--582.

\bibitem{Langbein2018}
W.~Langbein, \emph{No exceptional precision of exceptional-point sensors}, Phys.\ Rev.\ A \textbf{98} (2018), 023805.

\bibitem{LauClerk2018}
H.-K. Lau and A.~A. Clerk, \emph{Fundamental limits and non-reciprocal approaches in non-Hermitian quantum sensing}, Nat.\ Commun.\ \textbf{9} (2018), 4320.

\bibitem{Lienhard2020}
V.~Lienhard, P.~Scholl, S.~Weber, D.~Barredo, S.~de L\'es\'eleuc, R.~Bai, N.~Lang, M.~Fleischhauer, H.~P. B\"uchler, T.~Lahaye, and A.~Browaeys, \emph{Realization of a density-dependent Peierls phase in a synthetic, spin-orbit coupled Rydberg system}, Phys.\ Rev.\ X \textbf{10} (2020), 021031.

\bibitem{MiriAlu2019}
M.-A. Miri and A.~Al\`u, \emph{Exceptional points in optics and photonics}, Science \textbf{363} (2019), eaar7709.

\bibitem{Ozdemir2019}
\c{S}.~K. \"Ozdemir, S.~Rotter, F.~Nori, and L.~Yang, \emph{Parity--time symmetry and exceptional points in photonics}, Nat.\ Mater.\ \textbf{18} (2019), 783--798.

\bibitem{Petermann1979}
K.~Petermann, \emph{Calculated spontaneous emission factor for double-heterostructure injection lasers with gain-induced waveguiding}, IEEE J.\ Quantum Electron.\ \textbf{15} (1979), 566--570.

\bibitem{Peyronel2012}
T.~Peyronel, O.~Firstenberg, Q.-Y. Liang, S.~Hofferberth, A.~V. Gorshkov, T.~Pohl, M.~D. Lukin, and V.~Vuleti\'c, \emph{Quantum nonlinear optics with single photons enabled by strongly interacting atoms}, Nature \textbf{488} (2012), 57--60.

\bibitem{RoyKailath1989}
R.~Roy and T.~Kailath, \emph{ESPRIT---estimation of signal parameters via rotational invariance techniques}, IEEE Trans.\ Acoust.\ Speech Signal Process.\ \textbf{37} (1989), 984--995.

\bibitem{Saffman2010}
M.~Saffman, T.~G. Walker, and K.~M{\o}lmer, \emph{Quantum information with Rydberg atoms}, Rev.\ Mod.\ Phys.\ \textbf{82} (2010), 2313--2363.

\bibitem{Siegman1989}
A.~E. Siegman, \emph{Excess spontaneous emission in non-Hermitian optical systems. I. Laser amplifiers}, Phys.\ Rev.\ A \textbf{39} (1989), 1253--1263.

\bibitem{Sumarac2026}
T.~\v{S}umarac, E.~H. Qiu, S.~Tsesses, P.~Niu, A.~J. Menssen, W.~Xu, V.~Walther, U.~Deli\'c, S.~Choi, M.~D. Lukin, and V.~Vuleti\'c, \emph{Controlling Rydberg atom-polariton interactions: from exceptional points to fast readout}, Phys.\ Rev.\ X (2026); arXiv:2601.06345.

\bibitem{Tellegen1948}
B.~D.~H. Tellegen, \emph{The gyrator, a new electric network element}, Philips Res.\ Rep.\ \textbf{3} (1948), 81--101.

\bibitem{Tiarks2014}
D.~Tiarks, S.~Baur, K.~Schneider, S.~D\"urr, and G.~Rempe, \emph{Single-photon transistor using a F\"orster resonance}, Phys.\ Rev.\ Lett.\ \textbf{113} (2014), 053602.

\bibitem{Wiersig2014}
J.~Wiersig, \emph{Enhancing the sensitivity of frequency and energy splitting detection by using exceptional points: Application to microcavity sensors for single-particle detection}, Phys.\ Rev.\ Lett.\ \textbf{112} (2014), 203901.

\bibitem{Wiersig2020}
J.~Wiersig, \emph{Review of exceptional point-based sensors}, Photonics Res.\ \textbf{8} (2020), 1457--1467.

\end{thebibliography}
\end{document}